\documentclass[11pt,a4paper]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.35cm]{geometry}
\usepackage{amssymb,mathtools,alltt}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\hypersetup{pdftitle={A counterexample to Davidson's three-color conjecture for monomial Cayley graphs, checked in Lean 4},pdfauthor={Romain Kocupyr}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\norm}[1]{\lVert #1\rVert_1}
\newcommand{\id}[1]{\texttt{#1}}

\title[A counterexample to a three-color conjecture]{A counterexample to Davidson's three-color conjecture for monomial Cayley graphs, checked in Lean 4}
\author{Romain Kocupyr}
\thanks{Independent researcher. ORCID: \href{https://orcid.org/0009-0004-3798-8232}{0009-0004-3798-8232}. Questions and corrections: GitHub Issues of the repository~\cite{repo}.}
\date{December 25, 2026}

\begin{document}

\begin{abstract}
For a complex number $\alpha$ of modulus one, the monomial Cayley graph $\Gamma_\alpha$ has vertex set $\Z[\alpha]$, and two vertices are adjacent when they differ by $\pm\alpha^n$ for some $n\ge0$. Davidson conjectured that $\Gamma_\alpha$ is $3$-colorable whenever $\alpha$ is algebraic but not an algebraic integer. We describe a counterexample of degree $12$. A proper $3$-coloring of its graph would lift to commuting permutations of $\Z[\alpha]\times\Z$, and the relation satisfied by $\alpha$ would then produce an infinite sequence with values in $\{\pm1,\pm3,\pm5\}$ subject to explicit linear inequalities. A finite certificate with 6{,}404 nodes shows that no such sequence exists. The refutation of the conjecture, certificate included, is checked by the Lean~4 kernel without \texttt{native\_decide}. With the known upper bound of García-Marco, Knauer and Menara, the chromatic number of this graph is exactly $4$; that bound and the exact degree are not part of the formal proof.
\end{abstract}

\maketitle

\section{Introduction}

Let $\alpha\in\C$ with $|\alpha|=1$. The \emph{monomial Cayley graph} $\Gamma_\alpha$ is the graph on the additive group $\Z[\alpha]$ in which $u$ and $v$ are adjacent when $v-u=\pm\alpha^n$ for some integer $n\ge0$. All its edges have length one, so it is a unit-distance graph in the plane. Davidson~\cite{Davidson} introduced these graphs, with one or several parameters $\alpha$, to study how algebraic relations between unit directions affect the chromatic number of the plane.

Suppose that $\alpha$ is algebraic but not an algebraic integer, and let $a\ge2$ be the leading coefficient of its primitive integer minimal polynomial. A theorem of García-Marco, Knauer and Menara~\cite[Theorem~4.3]{GKM} on semiminimal Cayley graphs gives $\chi(\Gamma_\alpha)\le4$, and $\chi(\Gamma_\alpha)\le3$ when $a\ge3$; see \cite[Theorem~4.1]{Davidson}. Only the case $a=2$ is left open, and there Davidson proposed the following.

\medskip
\noindent\textbf{Conjecture} (Davidson~\cite[Conjecture~4.3]{Davidson}). \emph{If $|\alpha|=1$ and $\alpha$ is algebraic but not an algebraic integer, then $\chi(\Gamma_\alpha)\le3$.}
\medskip

He proved it for $\alpha$ of degree at most $8$, and showed that a counterexample must pass several arithmetic tests \cite[Proposition~4.5, Corollary~4.6]{Davidson}. We describe a counterexample of degree $12$.

\begin{theorem}\label{thm:main}
There is a complex number $\alpha$ of modulus one, algebraic over $\Q$ and not an algebraic integer, such that $\Gamma_\alpha$ is not $3$-colorable. One can take for $\alpha$ a root of
\[
 P(X)=2X^{12}+2X^{11}+X^{10}-X^9-2X^8-X^7-X^6-X^5-2X^4-X^3+X^2+2X+2 .
\]
\end{theorem}

The conjecture is stated in the Formal Conjectures repository~\cite{FC}. The theorem verified by the Palomar Registry~\cite{Palomar} (see Section~\ref{sec:formal}) is its negation, with the definition of the graph taken from~\cite{FC} without change:
\begin{quote}\small\begin{minipage}{\linewidth}
\begin{alltt}
def monomialCayleyGraph (\(\alpha\) : \(\mathbb{C}\)) : SimpleGraph (Algebra.adjoin \(\mathbb{Z}\) \{\(\alpha\)\}) :=
  SimpleGraph.fromRel fun u v =>
    \(\exists\) n : \(\mathbb{N}\), (v : \(\mathbb{C}\)) - u = \(\alpha\) ^ n \(\lor\) (v : \(\mathbb{C}\)) - u = -\(\alpha\) ^ n

theorem not_chromaticNumber_le_three_of_not_isIntegral :
    \(\neg\) (\(\forall\) (\(\alpha\) : \(\mathbb{C}\)), \(\|\alpha\|\) = 1 \(\to\) IsAlgebraic \(\mathbb{Q}\) \(\alpha\) \(\to\) \(\neg\) IsIntegral \(\mathbb{Z}\) \(\alpha\) \(\to\)
      (monomialCayleyGraph \(\alpha\)).chromaticNumber \(\le\) 3)
\end{alltt}
\end{minipage}\end{quote}

\subsection*{Scope} The proof is computer-assisted: the certificate of Section~\ref{sec:cert} is part of the argument. The theorem checked by the registry is the negation displayed above. The polynomial $P$ does not appear in it, but only in the auxiliary results \id{nonVacuity} and \id{not\_colorable\_of\_relation}, which together give Theorem~\ref{thm:main}. The statements of Section~\ref{sec:compl}, including the value $\chi(\Gamma_\alpha)=4$, are not formalized. Davidson's other conjecture, that $\chi(\Gamma_\alpha)\le4$ for every $\alpha$ of modulus one \cite[Conjecture~4.7]{Davidson}, is not addressed; by the theorem of~\cite{GKM}, no algebraic number that is not an algebraic integer can contradict it. We make no claim of priority.

\section{The algebraic number}\label{sec:alg}

Let
\[
 F(Y)=1+Y(Y^2-4)(Y+1)(2Y^2-3)=2Y^6+2Y^5-11Y^4-11Y^3+12Y^2+12Y+1 .
\]
Then $P(X)=X^6F(X+X^{-1})$. In particular $P$ is reciprocal, and the sum of the absolute values of its coefficients is $\norm P=19$.

\begin{proposition}[\id{nonVacuity}]\label{prop:alg}
There is $\alpha\in\C$ with $|\alpha|=1$ and $P(\alpha)=0$ that is algebraic over $\Q$ and is not an algebraic integer.
\end{proposition}

\begin{proof}
Since $F(-1/2)=-43/32$ and $F(0)=1$, the polynomial $F$ has a root $y\in(-1/2,0)$. Let $\alpha$ be one of the two numbers $(y\pm i\sqrt{4-y^2})/2$. Then $|\alpha|=1$ and $\alpha+\alpha^{-1}=y$, so $P(\alpha)=0$.

Let $G\in\Z[Y]$ divide $F$ and have degree at most $3$. As $F$ takes the value $1$ at $-2,-1,0$ and $2$, the integers $G(-2),G(-1),G(0),G(2)$ all lie in $\{1,-1\}$. Write $G=c_0+c_1Y+c_2Y^2+c_3Y^3$, so that $c_0=\pm1$. The number $G(2)-G(-2)=4(c_1+4c_3)$ is $0$ or $\pm2$, so $c_1=-4c_3$. Then $G(2)=c_0+4c_2=\pm1$ gives $c_2=0$, and $G(-1)=c_0+3c_3=\pm1$ gives $c_3=0$. Hence $G=\pm1$. If $y$ were an algebraic integer, its monic minimal polynomial $M$ would divide $F$ in $\Z[Y]$. As $M$ is not constant, $\deg M\ge4$, so the cofactor $F/M$ has degree at most $2$ and is $\pm1$. This is impossible, because $F$ has leading coefficient $2$. Hence $y$ is not an algebraic integer. Since $y$ is the sum of the two numbers $(y\pm i\sqrt{4-y^2})/2$, at least one of them is not an algebraic integer.
\end{proof}

The formal proof stops here and does not say which of the two signs is used. In fact both work, by complex conjugation.

\section{From colorings to integer sequences}\label{sec:lift}

For a finite sequence $w=(w_0,\dots,w_{m-1})$ of integers put $W(X)=\sum_jw_jX^j$, and let $\norm{PW}$ be the sum of the absolute values of the coefficients of $PW$.

\begin{proposition}[\id{valid\_of\_coloring}]\label{prop:seq}
Let $|\alpha|=1$ and $P(\alpha)=0$. If $\Gamma_\alpha$ is $3$-colorable, there is a sequence $(k_i)_{i\ge0}$ with values in $\{-5,-3,-1,1,3,5\}$ such that, for all $i\ge0$, $m\ge0$ and $w\in\Z^m$,
\begin{equation}\label{eq:ineq}
 3\,\Bigl|\sum_{j=0}^{m-1}k_{i+j}w_j\Bigr|\le\norm{PW}.
\end{equation}
\end{proposition}

\begin{proof}
Let $c:\Z[\alpha]\to\Z/3\Z$ be a proper coloring. For adjacent $u,v$ let $\delta(u,v)\in\{1,-1\}$ be the representative of $c(v)-c(u)$. For $n\ge0$ define a permutation of $\Z[\alpha]\times\Z$ by
\[
 T_n(x,t)=\bigl(x+\alpha^n,\;t+\delta(x,x+\alpha^n)\bigr).
\]
These permutations commute. Indeed $T_aT_b$ and $T_bT_a$ move the first coordinate in the same way, and their effects on the second coordinate differ by a sum of four signs. This difference is even, at most $4$ in absolute value, and divisible by $3$, since both sides are congruent to the same difference of colors. It is therefore $0$.

Because the $T_n$ commute, each polynomial $A=\sum_ja_jX^j\in\Z[X]$ defines a permutation $T(A)=\prod_jT_j^{a_j}$, and $T(A+B)=T(A)T(B)$. The permutation $T(A)$ moves the first coordinate by $A(\alpha)$. On each fiber $\{x\}\times\Z$ it moves the second coordinate by a constant that is at most $\norm A$ in absolute value, has the parity of $\norm A$, and is congruent to $c(x+A(\alpha))-c(x)$ modulo~$3$.

Apply this to $X^iP$. As $\alpha^iP(\alpha)=0$, the permutation $T(X^iP)$ preserves the fiber over $0$ and moves it by a multiple of $3$, say $3k_i$. This number is odd and at most $19$ in absolute value, so $k_i\in\{\pm1,\pm3,\pm5\}$. Finally $X^iPW=\sum_jw_jX^{i+j}P$, so $T(X^iPW)=\prod_jT(X^{i+j}P)^{w_j}$ moves the fiber over $0$ by $3\sum_jk_{i+j}w_j$. This is at most $\norm{X^iPW}=\norm{PW}$ in absolute value.
\end{proof}

In Lean, \id{valid\_of\_coloring} is stated for an arbitrary abelian group with a sequence of steps satisfying the relation; it is applied to $\Z[\alpha]$ and the steps $\alpha^j$ in \id{not\_colorable\_of\_relation}.

Summing the signs $\delta$ along walks is a standard device. Cereceda, van den Heuvel and Johnson~\cite{CHJ} use the resulting weights of cycles to study recolorings. On a box in $\Z^d$ every proper $3$-coloring lifts in this way to an integer-valued height function; see \cite[Section~2.2.4]{Peled}, where it is also noted that this can fail on a torus. It fails here as well. The $4$-cycles $x,\,x+\alpha^m,\,x+\alpha^m+\alpha^n,\,x+\alpha^n$ have winding number zero, but the relation $P(\alpha)=0$ gives closed walks of odd length $19$, whose winding is therefore nonzero. Inequality \eqref{eq:ineq} says that these windings must be compatible with all the closed walks obtained from them by concatenation and cancellation.

\section{Excluding the sequences}\label{sec:cert}

Call a sequence $(k_i)_{i\ge0}$ \emph{valid} if it takes values in $\{\pm1,\pm3,\pm5\}$ and satisfies \eqref{eq:ineq} for all $i$, $m$ and $w$, whether or not it comes from a coloring. A finite word over $\{\pm1,\pm3,\pm5\}$ is \emph{bad} if in every valid sequence it occurs at only finitely many positions. The following rules hold.
\begin{enumerate}
\item[(a)] \emph{Inequality.} If $3|\sum_jv_jw_j|>\norm{PW}$ for some $w$ of the same length as $v$, then $v$ is bad.
\item[(b)] \emph{Extension.} A word that contains a bad factor is bad.
\item[(c)] \emph{Sign.} If $v$ is bad, so is $-v$, since the negative of a valid sequence is valid.
\item[(d)] \emph{Branching.} If the six words $vx$ with $x\in\{\pm1,\pm3,\pm5\}$ are bad, then $v$ is bad. The same holds for the six words $xv$.
\end{enumerate}
In the second case of (d), an occurrence of $v$ at a position $i\ge1$ is preceded by a letter. The definition of ``bad'' disregards finitely many positions, so the start of the sequence plays no role.

For example, take $v=(-5,1)$ and $w=(2,-1)$. The left-hand side of \eqref{eq:ineq} is $3\cdot|{-10}-1|=33$. The coefficients of $P(X)(2-X)$, from degree $0$ to $13$, are
\[
 4,\,2,\,0,\,-3,\,-3,\,0,\,-1,\,-1,\,-3,\,0,\,3,\,3,\,2,\,-2,
\]
with absolute sum $27$. So $-5$ is followed by $1$ in no valid sequence.

\begin{proposition}[\id{noSequence}]\label{prop:none}
There is no valid sequence.
\end{proposition}

The proof is a directed acyclic graph with 6{,}404 nodes. Each node carries a word and asserts that this word \emph{and its reversal} are bad. Table~\ref{tab:dag} gives its size. Since $P$ is reciprocal, reversing both $v$ and $w$ changes neither side of the inequality in (a); in Lean the two orientations of each leaf are nevertheless checked separately, which makes 3{,}166 evaluations. At a branching node, each of the six extended words is obtained from an earlier node by rules (b) and (c) and by reversal, and the two forms of rule (d) treat the two orientations. The last node carries the empty word. The empty word occurs at every position of every sequence, so it can be bad only if there is no valid sequence.

\begin{table}[ht]
\caption{The certificate.}\label{tab:dag}
\centering\small
\begin{tabular}{@{}lr@{}}
\toprule
Leaves, rule (a) & 1{,}583\\
Branching nodes, rule (d) & 4{,}821\\
Total & 6{,}404\\
\midrule
Longest word at a leaf & 50\\
Largest $\sum_j|w_j|$ at a leaf & 1{,}051{,}767\\
Least excess of the left-hand side over the right-hand side at a leaf & 2\\
Length of the longest path & 68\\
\bottomrule
\end{tabular}
\end{table}

The multipliers $w$ were found by a computer search. The proof does not depend on how they were found, since the kernel evaluates every inequality in integer arithmetic. Theorem~\ref{thm:main} follows from Propositions~\ref{prop:alg}, \ref{prop:seq} and~\ref{prop:none}.

\section{Complements outside the formal proof}\label{sec:compl}

\begin{proposition}\label{prop:compl}
The polynomial $P$ is irreducible over $\Q$ and its twelve roots have modulus one. For each root $\alpha$ of $P$, the number $\alpha$ is not an algebraic integer and $\chi(\Gamma_\alpha)=4$.
\end{proposition}

\begin{proof}
The argument of Proposition~\ref{prop:alg} shows that $F$ has no factor in $\Z[Y]$ of degree $1$, $2$ or $3$; as $F$ is primitive, it is irreducible over $\Q$ by Gauss's lemma. The values of $F$ at
\[
 -2,\quad -\tfrac32,\quad -1,\quad -\tfrac12,\quad 0,\quad \tfrac32,\quad 2
\]
are $1,-\tfrac{31}{32},1,-\tfrac{43}{32},1,-\tfrac{283}{32},1$. So $F$ has six real roots, all in $(-2,2)$, and each gives two conjugate roots of $P$ of modulus one. Such a root $\alpha$ is nonreal and quadratic over the real field $\Q(\alpha+\alpha^{-1})$, which has degree $6$. Hence $\alpha$ has degree $12$ and $P$ is irreducible. Since $P$ is primitive with leading coefficient $2$, its roots are not algebraic integers. Propositions~\ref{prop:seq} and~\ref{prop:none} apply to every root and give $\chi(\Gamma_\alpha)\ge4$. The opposite inequality is the theorem of García-Marco, Knauer and Menara~\cite{GKM}.
\end{proof}

The example is consistent with Davidson's necessary conditions \cite[Proposition~4.5]{Davidson}: the leading and constant coefficients of $P$ are $2$, $F(Y)-1$ is a multiple of $Y(Y^2-4)$, and $F(Y)\equiv-3-2Y$ modulo $Y^2-2$, whose norm $|9-8|=1$ is one of the two values allowed there. Finally, no cyclotomic polynomial divides $P$ modulo $3$, as a direct computation shows. His bound says that a counterexample has degree at least $10$. We do not know whether degree $10$ occurs.

By the theorem of de Bruijn and Erd\H{o}s~\cite{BE}, some finite subgraph of $\Gamma_\alpha$ already has chromatic number $4$. The repository describes an explicit but very large one: the subgraph induced on all sums of at most 19{,}998{,}336 terms $\pm\alpha^n$ with $0\le n\le79$. The argument is written in \texttt{docs/PROOF\_v1.md}. Its finite part is a separate certificate checked by a Python program, and none of it is formalized in Lean. We made no attempt to find a small one.

\section{Formal development and verification}\label{sec:formal}

The development consists of 24 Lean files, with 51{,}526 lines, using the module system of Lean 4.36.0~\cite{Lean} and Mathlib~\cite{Mathlib} at commit \texttt{fc4f59e5}. Most of the lines are the generated certificate. The file \id{Challenge.lean} contains only the definition and the statement, with a deliberate \id{sorry}. The other files contain no \id{sorry} and no \id{native\_decide}. The theorem depends only on the axioms \id{propext}, \id{Classical.choice} and \id{Quot.sound}.

\begin{table}[ht]
\caption{Provenance.}\label{tab:prov}
\centering\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{10.4cm}@{}}
\toprule
Repository & \href{https://github.com/RoaminS/monomial-cayley-disproof-lean4}{\texttt{github.com/RoaminS/monomial-cayley-disproof-lean4}}\\
Commit & \texttt{f8b9cf4f7636cb8d13b6a9d1c83bd1b4f3ec255b}\\
Palomar Registry & \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-25-000121&version=1}{\texttt{PALOMAR-2026-12-25-000121}}, version 1\\
Verification run & \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/51628589427}{\texttt{51628589427}}, 6 min 27 s for the whole workflow\\
Archive & \href{https://doi.org/10.5281/zenodo.25637395}{\texttt{doi:10.5281/zenodo.25637395}} (release v1.0.0)\\
\bottomrule
\end{tabular}
\end{table}

The Palomar Registry~\cite{Palomar} rebuilt the project in a Bubblewrap sandbox. Lean's comparator, run by the registry, confirmed that \id{Solution.lean} proves the statement of \id{Challenge.lean}, and the independent kernels \id{con-ron} and \id{nanoda} accepted the exported proof. The compared declaration lives in the namespace \id{Arxiv2610\_09474}, because the registry requires unescaped names; the definition is otherwise that of~\cite{FC}, and the statement is the negation of the one given there. Two Python programs in the repository replay the certificates outside Lean, and the formal proof does not depend on them.

These checks certify the formal statement. The registry's editorial review was automated, with outcome ``neutral'' and one remark on the label of a source in the metadata. The work has not been refereed by a human expert. The present text is an informal account; where it and the Lean sources differ, the sources are authoritative.

\begin{remark}
The README of the archived commit credits the bound $\chi(\Gamma_\alpha)\le4$, and the bound $\chi(\Gamma_\alpha)\le3$ for $a\ge3$, to Davidson; the registry entry does the same for the second one. As he states in \cite[Theorem~4.1]{Davidson}, both are due to García-Marco, Knauer and Menara~\cite{GKM}. The proofs are not affected.
\end{remark}

\section*{Use of AI and responsibility}
The proof and the Lean development were produced with AI systems (OpenAI GPT-6.3 Astra (high) in Codex and Google Gemini~4 Neon (xhigh) in Antigravity) directed by the author. This note was drafted by Anthropic Claude Opus~5.6 in Claude desktop from the documentation and sources of the repository. The Lean kernel certifies the formal statement, but not this exposition, its account of the literature, or the novelty of the result. The author takes responsibility for the content.

\end{document}